\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{A sharp normalized Lech inequality}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={A Sharp Normalized Lech Inequality in All Dimensions},
  pdfkeywords={Hilbert--Samuel multiplicity, colength, monomial ideals, mixed multiplicities}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}

\setlist{itemsep=2pt,topsep=4pt}

\allowdisplaybreaks[2]
\begin{document}
\title{A Sharp Normalized Lech Inequality in All Dimensions}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Let $I$ be an $\mathfrak n$-primary ideal in a Noetherian local ring
$(A,\mathfrak n)$ of dimension $n\ge1$. We prove that its colength is at least
\[
  \frac{x(x+1)\cdots(x+n-1)}{n!},\qquad
  x=\bigl(e(I)/e(A)\bigr)^{1/n}.
\]
This answers a question of Huneke. Equality forces $x$ to be an
integer and determines $I$ uniquely for each such $x$. The possible
values are precisely the positive integers at most the Samuel slope
of the reduced union of the top-dimensional components of the
completion. In a regular local ring the equality ideals are exactly
the powers of $\mathfrak n$. We prove the coordinate inequality
conjectured by Ma and Smirnov and deduce the mixed multiplicity
and generator bounds formulated by Huneke, Smirnov and Validashti.
The first proof combines interpolation on a subdivided cube with
a sharp volume inequality for coordinate sections. The second
counts monomials in ordinary powers and works over the original
residue field.
\end{abstract}


\section{Introduction}
Let $(A,\mathfrak n)$ be a Noetherian local ring of dimension $n\ge1$.
For an $\mathfrak n$-primary ideal $I$ write $\ell(A/I)$ for its
colength, $e(I)=\lim_{q\to\infty} n!\ell(A/I^q)/q^n$ for its
Hilbert--Samuel multiplicity and $e(A)=e(\mathfrak n)$.
Lech's inequality \cite{Lech} gives
\[
                 e(I)\le n!\,e(A)\ell(A/I).
\]
For $I=\mathfrak n^a$ in a regular local ring, $e(I)=a^n$ whereas
$n!\ell(A/I)=a(a+1)\cdots(a+n-1)$. Thus the leading term in
Lech's bound is sharp, but the gap grows like $\binom n2 a^{n-1}$
when $n>1$. Can one recover all the lower-order terms for every ideal?

Write $P_n(x)=\prod_{i=0}^{n-1}(x+i)$. Huneke asked whether
$P_n(e(I)^{1/n})\le n!\,e(A)\ell(A/I)$, a question studied by
Ananthnarayan and Validashti and recorded in
\cite[Question~1.1]{HSV}. We prove the following normalized form.

\begin{theorem}[Sharp normalized Lech inequality]\label{thm:lech}
Let $(A,\mathfrak n)$ be a Noetherian local ring of dimension
$n\ge1$ and $I$ an $\mathfrak n$-primary ideal. Then
\begin{equation}\label{eq:lech}
   \boxed{\quad P_n\!\left(\left(\frac{e(I)}{e(A)}\right)^{1/n}\right)
                         \le n!\,\ell(A/I).\quad}
\end{equation}
If $A$ is regular, equality holds exactly for powers of
$\mathfrak n$. In particular the answer to
\cite[Question~1.1]{HSV} is affirmative, since
$P_n(c^{1/n}x)\le cP_n(x)$ for $c\ge1$, $x\ge0$.
\end{theorem}

For $n>1$ and $e(A)>1$ the comparison with Huneke's bound
is strict. The reduction of \cite[Section~3]{HSV} already
shows that the universal normalized inequality follows from the
regular case. We track equality through this reduction in Section~5.

\paragraph{Which ideals attain the bound?}
Let $D$ be the quotient of $\widehat A$ by the intersection of its
top-dimensional minimal primes. For an integer $a\ge1$, let $C_a$
be the inverse image in $A$ of the integral closure of $(\mathfrak nD)^a$.
Theorem~\ref{thm:eqall} and Corollary~\ref{cor:slope} give the classification
\[
  I\text{ attains equality}\quad\Longleftrightarrow\quad
  I=C_a\quad\text{for some integer }1\le a\le\sigma(D),
\]
where $\sigma(D)$ is the Samuel slope of \cite{BBE}, taken to be
infinite when $D$ is regular. For $I=C_a$ in this range, $e(I)=a^ne(A)$.
Thus the number of equality ideals is $\lfloor\sigma(D)\rfloor$
when $D$ is singular. Even a normal isolated singularity can admit
equality ideals other than powers. For instance, in
$\mathbb C[[x,z,y]]/(y^2-x^5-z^5)$ the ideal $(y,x^2,xz,z^2)$
attains equality (Example~\ref{ex:double}).

\paragraph{The two estimates in the geometric proof.}
Huneke, Smirnov and Validashti proved their mixed multiplicity bound
in dimensions at most three \cite[Corollaries~4.5 and~5.2]{HSV}.
Ma and Smirnov proposed an alternating sum of coordinate colengths
for monomial ideals and proved the three-dimensional case
\cite[Theorem~7.1.2 and Conjecture~7.3.1]{MS}.
They also showed how their conjecture implies the mixed bound
\cite[Theorem~7.3.5]{MS}. We use the numbering of the cited
arXiv versions throughout.

The difficulty with the alternating sum is that replacing individual
colengths by volume estimates need not preserve the inequality.
Section~3 first assigns nonnegative weights to lattice columns by
interpolating a convex height function on slabs of the unit cube.
Only after summing do we express these weights in terms of coordinate
colengths. Exactness on powers determines every coefficient.

For a monomial ideal $I$ in $n$ variables let $E_j$ be the average
multiplicity on coordinate $j$-planes. With $c(n,j)$ denoting
unsigned Stirling numbers of the first kind, the two estimates are
first kind, the two steps yield
\[
 n!\ell(A/I)\ \ge\ \sum_{j=1}^n c(n,j)E_j
        \ \ge\ \sum_{j=1}^n c(n,j)e(I)^{j/n}.
\]
The first inequality follows by Stirling inversion. For the second,
Section~4 constructs a supporting bound for the Newton polyhedron
from the volumes of its coordinate sections. It gives a lower
bound even for the geometric mean of the section multiplicities.
In dimension three the conclusion for a regular local ring is
\[
 e(I)+3e(I)^{2/3}+2e(I)^{1/3}\le6\ell(A/I).
\]

In Section~7 we deduce \cite[Conjectures~2.4 and~7.1]{HSV}
using the mixed multiplicity inequalities of Rees and Sharp and
the implication in \cite[Theorem~7.3]{HSV}.

\paragraph{A discrete proof.}
Section~\ref{sec:finite} gives a second route to Theorem~\ref{thm:lech}.
Proposition~\ref{prop:finite} gives two estimates for the colengths
of ordinary powers on coordinate subspaces at each positive integer
$q$. For instance, for a finite-colength monomial ideal $M$ in two
variables and either coordinate axis $B$, the signed estimate gives
\[
 \ell(R/M^q)\le q^2\ell(R/M)-\binom q2\ell(R_B/M_B)
 \qquad(q\ge1),
\]
where $R_B$ and $M_B$ denote the coordinate restriction of the
ring and the ideal. The leading terms of the two bounds give
the signed and positive inequalities of Section~3. A colon ideal
takes the place of the volume argument, and a filtration by monomials
in generators of $\mathfrak n$ replaces linear Noether normalization.

\paragraph{Relation to asymptotic bounds.}
The asymptotic problem in \cite{HMQS,CL} asks how large
$e(I)/(n!\ell(A/I))$ can be as the colength tends to infinity
in a fixed ring. Our bound retains the factor $e(A)$ and controls
the lower-order terms for each ideal. It does not in general give
the optimal asymptotic constant for a fixed singular ring.
The attainment result of Chen and Liu \cite[Theorem~1.13(i)]{CL}
concerns \cite[Conjecture~3.3.1]{MS}, a different question
from the coordinate inequality proved here.

\section{Monomial ideals and heights}\label{sec:newton}
Throughout, $[n]=\{1,\ldots,n\}$ and $\mathbb N$ includes zero.
Let $R=k[[x_1,\ldots,x_n]]$ or $k[x_1,\ldots,x_n]_{(x_1,\ldots,x_n)}$
and let $\mathfrak m$ be its maximal ideal. For an
$\mathfrak m$-primary monomial ideal $I$, let
$u_1,\ldots,u_r$ be the exponent vectors of a generating set of monomials. Its Newton polyhedron is
\[
 P=\operatorname{conv}\{u_1,\ldots,u_r\}+\R_{\ge0}^n.
\]
The complementary region $K=\R_{\ge0}^n\setminus P$ is bounded
because $I$ contains a power of each variable. On a coordinate
face the polyhedron restricts to the Newton polyhedron of the
image ideal. Indeed a convex combination having zero in a
coordinate uses only vectors with zero in that coordinate.

\begin{lemma}\label{lem:vol}
One has $e(I)=n!\operatorname{vol}_n(K)$. With the last axis
distinguished, put $h(z)=\min\{t\ge0:(z,t)\in P\}$. Then $h$
is convex, nonincreasing in each coordinate and zero outside a
bounded set. For $z\in\Z_{\ge0}^{n-1}$ the number $H(z)$ of
standard monomials above $z$ satisfies $H(z)\ge h(z)$.
\end{lemma}
\begin{proof}
For every integer $q\ge1$, the exponents of $I^q$ lie in $qP$ and include every
lattice point of $(q+r)P$. For the second inclusion write the
point as $\sum a_i u_i+w$ with $a_i\ge0$, $\sum a_i=q+r$
and $w\ge0$. Rounding down the $a_i$ leaves at least $q$
generators, counted with multiplicity, whose exponent sum is
coordinatewise at most the given point. Thus $\ell(R/I^q)$ lies
between the lattice counts in $qK$ and $(q+r)K$. After division by
$q^n$ both tend to $\operatorname{vol}_n(K)$ by Riemann integration.
The epigraph of $h$ is $P$ in the orthant. The first exponent
in the column belonging to the ideal is $H(z)$, proving the claim.
\end{proof}

For example $I=(x^2,y^2)$ and $(x,y)^2$ have the same $P$
but colengths four and three. At $z=1$ the first ideal has
$H(1)=2$ and $h(1)=1$. Thus the comparison must accommodate
holes in the exponent set.

\section{Positive interpolation and the coordinate inequality}

Let $I$ be a primary monomial ideal at the origin in $n$
variables over any field. Distinguish one variable and write
the others as $x_1,\ldots,x_{n-1}$. For $U\subseteq[n-1]$
let $L_U$ denote the colength after setting $x_i=0$ for
$i\in U$, so $L_\varnothing$ is the original colength.
Write $S(n,j)$ for the Stirling numbers of the second kind
and $c(n,j)$ for the unsigned Stirling numbers of the first
kind. Thus
\begin{equation}\label{eq:stirling}
 x^n=\sum_{j=1}^n(-1)^{n-j}S(n,j)P_j(x),
 \qquad P_n(x)=\sum_{j=1}^n c(n,j)x^j .
\end{equation}

\begin{theorem}[Coordinate sections]\label{thm:ms}
For every choice of distinguished variable one has
\begin{equation}\label{eq:ms}
 e(I)\le \sum_{k=0}^{n-1}
   \frac{(-1)^k (n-k)!\, S(n,n-k)}{\binom{n-1}{k}}
               \sum_{\substack{U\subseteq[n-1]\\ |U|=k}} L_U .
\end{equation}
Equality holds for every power of the maximal ideal.
This is \cite[Conjecture~7.3.1]{MS} with $d=n-1$.
\end{theorem}

\begin{proof}
The case $n=1$ is immediate. Put $d=n-1$ and take height
$h$ over the nonnegative $d$-orthant in the distinguished
direction, as in Lemma~\ref{lem:vol}.
Here $I$ need not be integrally closed. The integer column
length $H(z)$ counts all standard monomials over $z$, so
$H(z)\ge h(z)$ for integral $z$. By Fubini,
$e(I)=n!\int h$.

Subdivide the unit cube into slabs
\[
        Q_l=\{u\in[0,1]^d:l\le{\textstyle\sum_i}u_i\le l+1\},
                          \qquad l=0,\ldots,d-1.
\]
Every vertex is a zero-one vector. Two fractional coordinates
could be perturbed in opposite directions, while a single
fractional coordinate cannot occur at a vertex on an integral
sum hyperplane. On each slab choose a pulling triangulation
using a fixed ordering of the vertices: recursively cone from
the first vertex over the triangulated facets that omit it.
Integrate the affine interpolant
on every simplex. Convexity bounds the integral of $h$ on
each translated simplex by its volume times the average
of the vertex heights. All coefficients are nonnegative.
Average this rule over coordinate permutations inside the
unit cube. The resulting weight of a vertex depends only
on the number of ones in that vertex.

Use the same rule on all unit cubes in the orthant. Each
lattice point $z$ receives a total weight depending only
on its number $j$ of zero coordinates. Indeed a zero
coordinate forces the lower endpoint of the local cube,
whereas a positive coordinate allows either endpoint.
Call this weight $\omega_j$. Summing and then replacing
the lattice heights by column lengths gives
\[
          e(I)\le n!\sum_z\omega_{\#\{i:z_i=0\}}H(z).
\]
The replacement is legitimate before introducing any signed
coefficients. Write $n!\omega_j=\sum_{k=0}^j\binom jk b_k$
by triangular inversion. Since
$\sum_{z:\,z_i=0\ (i\in U)}H(z)=L_U$, the resulting bound
is $\sum_k b_k\sum_{|U|=k}L_U$.

To compute $b_k$, apply the rule to $\mathfrak m^s$ for
every positive integer $s$. The height
$(s-\sum_i z_i)_+$ is affine on each translated slab and
equals the column length on the lattice. Hence all steps
are equalities and
\[
 s^n=\sum_{k=0}^{n-1} b_k\binom{n-1}{k}
                          \frac{P_{n-k}(s)}{(n-k)!}.
\]
Comparing in the polynomial basis of \eqref{eq:stirling}
gives exactly \eqref{eq:ms}.
\end{proof}

For a nonempty coordinate set $B\subseteq[n]$, write $I_B$
for the ideal on its coordinate subspace. Let $E_j$ and $L_j$
be the averages of $e(I_B)$ and $\ell(R_B/I_B)$ over the sets
$B$ of size $j$, respectively, where $R_B$ is the corresponding
coordinate ring. For the rest of this section the integer subscripts
denote averages. We now apply the inversion used in
\cite[Theorem~7.3.5]{MS}.

\begin{corollary}\label{cor:positive}
One has $n!L_n\ge\sum_{j=1}^n c(n,j)E_j$.
\end{corollary}
\begin{proof}
For every $s\le n$ average \eqref{eq:ms} in dimension
$s$ first over the distinguished coordinate and then over
the $s$-element sets. Each surviving $j$-element set has
the same weight by symmetry, giving
\[
              E_s\le \sum_{j=1}^s (-1)^{s-j} S(s,j)j! L_j.
\]
Multiply by $c(n,s)\ge0$ and sum. The two triangular
matrices are inverse by \eqref{eq:stirling}.
\end{proof}

For example when $n=4$ the resulting inequality is
by powers of $E_4$ requires a lower bound for each $E_j$.
The usual mixed multiplicity inequalities give upper bounds
for general sections and do not supply this step.

\section{A sharp inequality for sections of a convex upper set}

Let $P$ be a closed convex subset of the nonnegative orthant
with $P+\mathbb R_{\ge0}^n=P$ and bounded complement $K$
in that orthant. For each nonempty $B\subseteq[n]$ put
\[
        v_B=|B|!\operatorname{vol}_{|B|}(K\cap\mathbb R^B),
               \qquad v=v_{[n]} .
\]
In the monomial case these are exactly the multiplicities
$e(I_B)$, because formation of the Newton polyhedron commutes
with restriction to a coordinate face. The factorials are
essential in the following comparison.

\begin{theorem}[Normalized coordinate volumes]\label{thm:sections}
For $1\le j\le n$,
\begin{equation}\label{eq:geom}
 \frac1{\binom nj}\sum_{|B|=j} v_B
    \ \ge\ \left(\prod_{|B|=j} v_B\right)^{1/\binom nj}
    \ \ge\ v^{j/n}.
\end{equation}
For $v>0$ and $1\le j<n$, equality in the second inequality
holds precisely when $K=\{x\ge0:\sum_i x_i/a_i<1\}$ for some
$a_i>0$. Equality in both inequalities then holds precisely when
all the $a_i$ are equal.
\end{theorem}

\begin{proof}
The cases $v=0$ and $n=1$ are immediate. Suppose $v>0$ and
$n\ge2$. Since $P$ is closed and omits zero, every nonempty
coordinate section has positive volume. Set
$b_i=v_{[n]\setminus\{i\}}$. We claim
\begin{equation}\label{eq:halfspace}
                  \sum_i b_i p_i\ge v\qquad(p\in P).
\end{equation}
Indeed for $0<t<1$ convexity gives $(1-t)P+tp\subseteq P$.
Consequently
\[
 K\cap(tp+\R_{\ge0}^n)\ \subseteq\ tp+(1-t)K .
\]
The part of $K$ outside $tp+\R_{\ge0}^n$ therefore has volume at least
$[1-(1-t)^n]v/n!$. It lies in the union of the strips in $K$
where $x_i<tp_i$. Every parallel slice of $K$ at $x_i=s\ge0$
projects into the slice at zero because $K$ is downward closed.
Thus
\[
 [1-(1-t)^n]\frac{v}{n!}
       \le t\sum_i p_i\frac{b_i}{(n-1)!}.
\]
Divide by $t$ and let $t$ decrease to zero. This proves
\eqref{eq:halfspace} without a boundary regularity assumption.

In particular $K$ contains the simplex $\{x\ge0:\sum_i b_i x_i<v\}$.
Comparing normalized volumes yields
\[
              v\ \ge\ \frac{v^n}{\prod_i b_i},
              \qquad \prod_i b_i\ge v^{n-1}.
\]
If equality holds, $K$ equals this simplex. Any extra point,
even one on the cutting hyperplane, has a relative neighbourhood
in $K$ adding positive volume. Conversely for intercepts $a_i>0$
one has $v_B=\prod_{i\in B}a_i$, giving equality in the geometric
mean bound for every $j$.

For $s\ge2$ apply the codimension-one result in every coordinate
$s$-plane and average logarithms. Each $(s-1)$-set occurs equally
often, so the mean logarithm at size $s-1$ is at least
$(s-1)/s$ times the mean at size $s$. Iteration gives the second
inequality of \eqref{eq:geom}. Equality at any $j<n$ requires
equality already at $s=n$. The first inequality is arithmetic
mean versus geometric mean. For a simplex and $j<n$, equality of
all $j$-fold products of intercepts forces all intercepts equal
by comparing sets differing in one element.
\end{proof}

For a convex body containing the origin in its interior, the dual
Bollob\'as--Thomason inequality \cite[Theorem~1.2]{Lia}, applied
to all coordinate $j$-planes, gives the opposite comparison
between the geometric mean of the factorial-normalized section
volumes and the normalized volume to the power $j/n$.
Here the complement of $K$ in the orthant is convex, and all
sections refer to the fixed coordinate axes. For background on
coconvex sets see \cite{KT,Sch}.

\section{The normalized bound for arbitrary local rings}

\begin{proof}[Proof of Theorem~\ref{thm:lech}]
For monomial ideals, Corollary~\ref{cor:positive} and
Theorem~\ref{thm:sections} give
\begin{equation}\label{eq:both}
        n!L_n\ge\sum_{j=1}^n c(n,j)E_j
                \ge\sum_{j=1}^n c(n,j)e(I)^{j/n}
                =P_n(e(I)^{1/n}).
\end{equation}
For $n\ge2$, equality forces $E_1=e(I)^{1/n}$. If the
axis intercepts are $a_i$, convexity gives
$e(I)\le\prod_i a_i$, and $E_1$ is their arithmetic mean.
Hence all $a_i$ are the same integer $a$ and $e(I)=a^n$.
The Newton complement must be the full simplex up to its
boundary. Indeed a point of $P$ strictly below its intercept
hyperplane would remove positive volume. Thus $I\subseteq
\mathfrak m^a$, and equality of colengths forces equality
of ideals. The case $n=1$ is immediate.

We give the reduction of \cite[Section~3]{HSV} in detail
to keep track of the factor $e(A)$ and the equality conditions.
A faithfully flat extension $A\to A[t]_{\mathfrak n A[t]}$
allows us to assume the residue field $k$ infinite, preserving
all lengths of the finite quotients in the calculation. Indeed
each composition factor extends to the new residue field $k(t)$,
and the maximal ideal extends to the maximal ideal. Applying
this to all powers also preserves both multiplicities.
An equality of extended ideals descends by faithful flatness.
Let $G=\operatorname{gr}_{\mathfrak n}A$ and let
$J=I^*=\ker(G\to\operatorname{gr}_{\mathfrak n}(A/I))$ be the
form ideal. Then
\[
 e(G)=e(A),\quad \dim_k G/J=\ell(A/I),\quad
 e(I,A)\le e(J,G),
\]
where graded multiplicities are taken at the homogeneous
maximal ideal. The last inequality follows from
$J^l\subseteq(I^l)^*$ by taking lengths and leading terms.
If $A$ is regular, $G$ is a polynomial ring. Passing to a
monomial initial ideal of $J$ preserves colength and the graded
Hilbert function, and can only increase multiplicity,
since $\operatorname{in}(J)^l\subseteq\operatorname{in}(J^l)$.
This proves the bound for a regular local ring, including
mixed characteristic. Equality there implies that the monomial
initial ideal is a power of the homogeneous maximal ideal.
The Hilbert function of $G/J$ then forces the same for $J$,
so $I\subseteq\mathfrak n^a$ with equality by colength.

In general take a linear Noether normalization
$S=k[z_1,\ldots,z_n]\subseteq G$ and put $B=J\cap S$.
Here $B$ is $S_+$-primary, since $J$ contains a power of $G_+$.
The rank of $G$ over $S$ is $e(G)$. Indeed, a basis of $G\otimes_S\operatorname{Frac}(S)$ over
the fraction field can be chosen among homogeneous generators of $G$.
These elements span a graded free $S$-submodule
with torsion quotient of dimension less than $n$. Comparing leading
terms gives the assertion. We have a graded injection $S/B\hookrightarrow G/J$.
Since $BG\subseteq J$, we obtain
\[
   e(J,G)\le e(BG,G)=\operatorname{rank}_S(G)e(B,S)
                                      =e(A)e(B,S).
\]
For the middle identity apply \cite[Corollary~11.2.6]{HS} to the
finite module $G_{S_+}$ over the local domain $S_{S_+}$, where
$G_{S_+}$ denotes localization at $S\setminus S_+$. Indeed
$G/S_+G$ is finite dimensional and connected graded, so its
positive part is nilpotent. Thus $G_+$ is the only maximal ideal
over $S_+$, and finite-length quotients have the same length over
both local rings because the residue fields agree. Consequently
\[
 P_n\bigl((e(I)/e(A))^{1/n}\bigr)
 \le P_n(e(B,S)^{1/n})\le n!\dim_k(S/B)\le n!\ell(A/I),
\]
where the middle inequality is the regular case.
\end{proof}

\begin{remark}
Regularity matters for the equality statement. In
$A=k[[x,y]]/(x^2)$ the ideal $I=(y)$ has $e(I)=e(A)=2$
and $\ell(A/I)=2$, so the inequality is strict.
In contrast $I=\mathfrak n$ gives equality in every ring.
For an equality example beyond powers take
$A=k[[x,y]]/(x^2,xy)$ and $I=(x,y^a)$ with $a\ge2$.
Then $e(A)=1$, $I^q=(y^{aq})$ for $q\ge2$, and
$\ell(A/I)=a=e(I)$. No power of $\mathfrak n$ equals $I$.
\end{remark}

\section{Equality in arbitrary local rings}\label{sec:all}
Write $\widehat A$ for the completion and let
$D=\widehat A/\bigcap_{\dim(\widehat A/\mathfrak p)=n}\mathfrak p$,
where the intersection runs over the top-dimensional minimal primes.
Write $\operatorname{edim}(C)$ for the dimension of the cotangent
space of a local ring $C$ over its residue field.

Write $\mathfrak d=\mathfrak nD$. For $a\ge1$ put
\[
 C_a=\{x\in A:\text{the image of }x\text{ in }D
                           \text{ lies in }\overline{\mathfrak d^a}\}.
\]
The map $A\to D$ need not be injective. Since
$A\to\widehat A/\mathfrak n^a\widehat A$ is surjective,
and $\mathfrak d^a\subseteq\overline{\mathfrak d^a}$, we have
$A/C_a\simeq D/\overline{\mathfrak d^a}$.

\begin{lemma}\label{lem:lengthD}
One has $\ell(A/C_a)\ge\binom{a+n-1}{n}$.
\end{lemma}
\begin{proof}
Set $G_D=\operatorname{gr}_{\mathfrak d}D$. For $d<a$, the
initial form of any element $u$ of order $d$ integral over
$\mathfrak d^a$ is nilpotent in $G_D$. Indeed in a monic
dependence equation of degree $r$ the term with coefficient
in $\mathfrak d^{ai}$, $i>0$, has order at least
$dr+(a-d)i>dr$. Thus $u^r$ vanishes in degree $dr$.
In each degree below $a$, every nonzero homogeneous element
of the kernel of $G_D\to\operatorname{gr}_{\mathfrak d}
(D/\overline{\mathfrak d^a})$ is such an initial form: subtract
a representative of higher order to lift it into the ideal.
Thus the kernel in these degrees lies in the nilradical.
A top-dimensional homogeneous prime
quotient of $G_D$ contains $n$ algebraically independent elements
of degree one: take a maximal algebraically independent subset
of the algebra generators of degree one in this domain of
transcendence degree $n$. Thus in each degree $d<a$ at least
$\binom{n+d-1}{d}$ dimensions survive. Summation proves the claim.
\end{proof}

\begin{theorem}\label{thm:eqall}
Equality in \eqref{eq:lech} holds if and only if there is
an integer $a\ge1$ such that
\begin{equation}\label{eq:eqall}
  \mathfrak n^a\subseteq I,\qquad
  \operatorname{edim}(A/I)\le n,\qquad
  ID\subseteq\overline{\mathfrak n^aD}.
\end{equation}
Here the bar denotes integral closure of an ideal in $D$.
In this case $e(I)=a^n e(A)$ and
$\operatorname{gr}_{\mathfrak n}(A/I)\simeq
 k[X_1,\ldots,X_n]/(X_1,\ldots,X_n)^a$ over the original
residue field $k$. If $A$ is formally equidimensional the last
condition in \eqref{eq:eqall} can be replaced by
$I\subseteq\overline{\mathfrak n^a}$ in $A$.
\end{theorem}
\begin{proof}
For $\mathfrak n^a\subseteq I$ the last condition is equivalent
to $e(I)=e(\mathfrak n^a)$. Indeed completion preserves multiplicity.
For each indicated prime $\mathfrak p$ write $\delta_{\mathfrak p}$
for the multiplicity of $\mathfrak n^a$ minus that of $I$ on
$\widehat A/\mathfrak p$. Each difference is nonnegative by inclusion.
The associativity formula \cite[Theorem~11.2.4]{HS} gives
\[
 a^n e(A)-e(I)=
 \sum_{\mathfrak p}\ell_{\widehat A_{\mathfrak p}}
   (\widehat A_{\mathfrak p})\,\delta_{\mathfrak p}.
\]
Every weight is positive. On $D$ the same differences occur
with weights one, since the localizations at its minimal primes
are fields. The individual multiplicities need not be preserved.
Hence the sum vanishes precisely when the two multiplicities on
$D$ agree. Rees's multiplicity theorem
\cite{Rees} in the form of \cite[Theorem~11.3.1]{HS} applies to
$\mathfrak d^a\subseteq ID$ since $D$ is complete and equidimensional.
When $A$ is formally equidimensional it applies directly to
$\mathfrak n^a\subseteq I$.

Suppose now that equality holds in \eqref{eq:lech}.
Use the notation and residue field extension of Section~5.
Strict monotonicity of $P_n$ in the final chain of inequalities forces
\[
 \frac{e(I)}{e(A)}=e(B,S),\qquad
 P_n(e(B,S)^{1/n})=n!\dim_k S/B=n!\dim_k G/J .
\]
Here $k$ temporarily denotes the enlarged residue field.
The regular equality case at $S_+$ forces $B=S_+^a$ for some
$a\ge1$, since both ideals are $S_+$-primary and contract back
from the localization.
The graded injection $S/B\to G/J$ is an isomorphism by dimension.
Since $G/J$ is the associated graded ring of $A/I$, degree $a$
vanishes and degree one has dimension at most $n$. Both facts
descend by flat base change. Nakayama's lemma on
$\mathfrak n^a(A/I)$ gives $\mathfrak n^a\subseteq I$.
As $e(B,S)=a^n$, the multiplicity comparison above gives the
last condition.

Conversely, the first two conditions give a graded surjection
from the stated truncated polynomial ring onto the associated
graded ring of $A/I$ over the original field. The third condition
gives $I\subseteq C_a$. Thus Lemma~\ref{lem:lengthD} yields
\[
 \binom{a+n-1}{n}\le\ell(A/C_a)\le\ell(A/I)\le\binom{a+n-1}{n}.
\]
Therefore $I=C_a$ and the graded surjection is an isomorphism.
Since $e(I)=a^ne(A)$ this proves equality without invoking the
main inequality in this direction.
\end{proof}

\begin{corollary}[The equality ideals and the Samuel slope]\label{cor:slope}
Let $\sigma$ be the Samuel slope of $D$, with value $+\infty$
for regular $D$. The equality ideals are exactly
\[
                    C_a,\qquad a\in\mathbb Z,\quad 1\le a\le\sigma .
\]
They are distinct and integrally closed. If $1\le b\le a\le\sigma$,
then $C_b=C_a+\mathfrak n^b$. There are infinitely many equality
ideals precisely when $D$ is regular.
\end{corollary}
\begin{proof}
The proof of Theorem~\ref{thm:eqall} gives uniqueness for each $a$.
Conversely $C_a$ meets the first and third conditions automatically,
so the remaining test is $\operatorname{edim}(D/\overline{\mathfrak d^a})
\le n$. Contraction of an integrally closed ideal is integrally
closed, and distinct admissible indices give distinct lengths.
For $1\le b\le a$ with $C_a$ an equality ideal, put
$J=C_a+\mathfrak n^b$. Then $\mathfrak n^b\subseteq J\subseteq C_b$
and $\operatorname{edim}(A/J)\le\operatorname{edim}(A/C_a)\le n$.
Theorem~\ref{thm:eqall} and uniqueness give $J=C_b$.

If $D$ is regular the dimension test holds for every $a$. Otherwise
write $\operatorname{edim}(D)=n+t$ with $t>0$.
Recall the ordered-generator description of the Samuel slope
\cite[Section~1.6]{BEG}, originating in \cite{BBE}:
\[
 \sigma=\sup_{y_1,\ldots,y_{n+t}}
            \min_{i>n}\bar\nu_{\mathfrak d}(y_i),
 \qquad
 \bar\nu_{\mathfrak d}(y)=
 \lim_{r\to\infty}\frac{\operatorname{ord}_{\mathfrak d}(y^r)}{r},
\]
over ordered minimal systems of generators of $\mathfrak d$.
Write $V_a=(\overline{\mathfrak d^a}+\mathfrak d^2)/\mathfrak d^2$.
Since the cotangent space of $D/\overline{\mathfrak d^a}$ is the
quotient of $\mathfrak d/\mathfrak d^2$ by $V_a$, the test is
$\dim_k V_a\ge t$. A choice of $t$ independent classes from
$V_a$ extends to a basis over any residue field. Lifting the chosen
classes inside $\overline{\mathfrak d^a}$ and using Nakayama,
we obtain the equivalent requirement that the last $t$ members
of some ordered minimal generating system lie in this ideal.

The maximal ideal of $D$ is contained in no minimal prime since
$D$ is equidimensional of positive dimension. For its finitely many
Rees valuations $v_l$, one has
\[
 y\in\overline{\mathfrak d^a}
 \ \Longleftrightarrow\
 v_l(y)\ge a\,v_l(\mathfrak d)\ \text{for every }l
 \ \Longleftrightarrow\ \bar\nu_{\mathfrak d}(y)\ge a
\]
by \cite[Remark~10.1.4 and Theorem~10.2.2]{HS} and
\cite[Theorem~2.4]{BBE2}. Normalize the valuations to have value
group $\mathbb Z$, allowing value $+\infty$ on their kernels.
With $N$ the least common multiple of the positive integers
$v_l(\mathfrak d)$, every finite minimum in the definition of
$\sigma$ belongs to $N^{-1}\mathbb Z$. Thus a finite supremum
is attained, even when $\sigma$ is an integer. An infinite supremum
allows every finite threshold. This proves the equivalence with
$a\le\sigma$, including $a=1$.
Finally $D$ is complete Noetherian, hence excellent, and reduced.
In the nonregular case its slope is finite by
\cite[Theorem~3.5]{BBE2}. This proves all assertions.
\end{proof}

\begin{example}[Normal isolated singularities]\label{ex:double}
Fix $n,a\ge2$, let $S=\mathbb C[[x_1,\ldots,x_n]]$,
$\mathfrak q=(x_1,\ldots,x_n)$ and put
\[
 A=S[y]/(y^2-\textstyle\sum_i x_i^{2a+1}),\qquad
 I=(y)+\mathfrak q^a A .
\]
The ring $A$ is finite over $S$ and its closed fibre is
$\mathbb C[y]/(y^2)$. Hence it is local with maximal ideal
$\mathfrak n=(y)+\mathfrak q A$ and is complete.
The right side of the equation for $y^2$ has odd order and hence
is not a square in the fraction field (order is additive on
products in $S$). Thus $A$ is a domain. Away from the closed point at least one partial derivative
is a unit in the localized ambient regular ring. The defining
equation is then outside the square of the local prime, so the
hypersurface is regular there. The hypersurface
is Cohen--Macaulay and regular in codimension one, hence normal
by Serre's criterion.

The free decomposition $A=S\oplus yS$ gives for $r\ge1$
\[
 I^r=\mathfrak q^{ar}\oplus y\mathfrak q^{a(r-1)}.
\]
Indeed $y^2\in\mathfrak q^{2a}$, and the right side is stable
under multiplication by $y$. Thus $e(I)=2a^n$ and
$\ell(A/I)=\binom{a+n-1}{n}$. The same calculation with exponent
one gives $e(A)=2$. Equality follows, although $I$ contains
$y\notin\mathfrak n^2$ and omits $x_1$. This computation of
lengths also works over any regular local base $S$ with
$y^2=f\in\mathfrak q^{2a}$, including mixed characteristic.

In the displayed complex example the admissible exponents are
exactly $1,\ldots,a$. To see the upper cutoff, for each $j$ map
$A$ to $\mathbb C[[t]]$ by $x_j\mapsto t^2$, all other $x_i\mapsto0$
and $y\mapsto t^{2a+1}$. Every element of $C_{a+1}$ must have
order at least $2a+2$ on every such arc, since $D=A$ and
integral dependence persists in a discrete valuation ring.
Any nonzero linear $x_j$ term gives order two on its arc. If
only the linear $y$ term is nonzero, its coefficient in degree
$2a+1$ cannot cancel: pure $x$ terms have even order and higher
terms involving $y$ have larger order. Thus
$C_{a+1}\subseteq\mathfrak n^2$, so its quotient has embedding
dimension $n+1$. The assertion follows from Corollary~\ref{cor:slope}.
\end{example}

\begin{example}[Why only top-dimensional components enter]
Let $A=k[[x,z,y]]/(xy,zy)$, $I=(y)+(x,z)^a$, $a\ge2$.
The plane $y=0$ is the only component of dimension two and has
generic length one. Thus $e(A)=1$, $e(I)=a^2$ and
$\ell(A/I)=\binom{a+1}{2}$. Equality holds. On the line
$x=z=0$, the image of $y$ is not integral over $(y^a)$.
As integral dependence survives quotient maps,
$I\not\subseteq\overline{\mathfrak n^a}$ in $A$.
\end{example}

\section{Mixed multiplicities and the number of generators}

We follow the indexing convention of \cite[Section~2.1]{HSV},
\[
 e(\mathfrak n^u I^v)=\sum_{i=0}^n\binom ni u^iv^{n-i}e_i
 \qquad (u,v>0).
\]
Write $e_i=e_i(\mathfrak n\mid I)$ for the mixed multiplicity
with $i$ copies of $\mathfrak n$ and $n-i$ of $I$. Thus
$e_0=e(I)$ and $e_n=e(A)$. Write $\mu(I)$ for the minimal
number of generators.
We say that $I$ is $\mathfrak n$-full if $(\mathfrak n I:x)=I$
for a general $x\in\mathfrak n$, making the residue field extension
of Section~5 first if necessary. Indeed, injectivity of multiplication
$A/I\to A/\mathfrak n I$ can be tested on the socle: every nonzero
submodule of $A/I$ meets it. On the socle this map depends linearly
on $x\bmod\mathfrak n^2$, since $\mathfrak n^2(I:\mathfrak n)
\subseteq\mathfrak n I$. Thus the condition is open.

For clarity, here is a valuation proof of the fullness assertion
of \cite[Section~2.2]{HSV} in the regular case, including finite
residue fields. Suppose $I$ is integrally closed and write
$\mathfrak n=(z_1,\ldots,z_n)$. In $A[T]_{\mathfrak n A[T]}$ take
$x=\sum_j z_jT^{j-1}$. Extend each Rees valuation $v$ of $I$
to polynomials by taking the minimum value of the coefficients of each nonzero polynomial.
This rule is multiplicative: after dividing each polynomial by
a coefficient of minimum value, reduce modulo the maximal ideal
of the valuation ring and multiply the two nonzero reductions.
Denominators in this localization have value zero and $v(x)=v(\mathfrak n)$.
If $xf\in\mathfrak n I A[T]_{\mathfrak n A[T]}$ for $f\in A[T]$,
then $v(f)\ge v(I)$ for every such $v$. Each coefficient of $f$
therefore belongs to $\overline I=I$ by the Rees valuation criterion
of \cite[Remark~10.1.4 and Theorem~10.2.2]{HS}. Clearing denominators proves fullness after
extension. When the original field is infinite, the same open
condition already has a rational point over that field.

\begin{corollary}\label{cor:hsv}
For every ring and ideal in Theorem~\ref{thm:lech},
\[
            \sum_{i=0}^{n-1} c(n,n-i)e_i
                             \le n!\,\ell(A/I)e(A).
\]
If $A$ is regular and $I$ is $\mathfrak n$-full, then
\[
            \sum_{i=1}^n c(n,n+1-i)e_i
                                  \le(n-1)!\,\mu(I).
\]
This includes integrally closed primary ideals in a regular
local ring. Both inequalities are sharp on powers in a
regular local ring.
\end{corollary}
\begin{proof}
For $n\ge2$ the Rees--Sharp inequalities \cite{RS} give
log-convexity of $(e_i)$ over every Noetherian local ring
\cite[Theorem~6.4]{GGV}. Comparing $\log e_i$ with the chord
joining the endpoints gives the first bound below. For $n=1$
it is an identity.
\[
      e_i\le e(A)^{i/n}e(I)^{(n-i)/n},\qquad
      \sum_{i=0}^{n-1} c(n,n-i)e_i
          \le e(A)P_n((e(I)/e(A))^{1/n}).
\]
Apply Theorem~\ref{thm:lech}.
For the second assertion we detail the implication in
\cite[Theorem~7.3]{HSV}. The one-dimensional case is
immediate since a one-dimensional regular local ring is a DVR.
The extension of Section~5 preserves $\mu(I)=\ell(I/\mathfrak n I)$
and all mixed coefficients by the multiplicity polynomial.
We may therefore assume the residue field infinite. For a general
$x\in\mathfrak n\setminus\mathfrak n^2$ write $A'=A/(x)$ and
use primes for images. Fullness gives
$(\mathfrak n I:x)=I$, and the cokernel of multiplication
by $x$ from $A/I$ to $A/\mathfrak n I$ therefore has length
$\mu(I)=\ell(A'/\mathfrak n'I')$. Apply the first inequality
to $\mathfrak n'I'$ in the regular ring $A'$.
We may choose $x$ superficial for all the required mixed terms
by intersecting finitely many dense open sets with the fullness
locus \cite[Remarks~2.1--2.2]{HSV}. For $0\le l\le n-1$,
restriction removes one copy of $\mathfrak n$, so the mixed
multiplicity with $l$ copies of $I'$ and $n-1-l$ copies of
$\mathfrak n'$ is $e_{n-l}$. For $l=0$ both sides are one.
By multilinearity the resulting inequality is
\[
 \sum_{j=1}^{n-1} c(n-1,j)\sum_{l=0}^j\binom jl e_{n-l}
      \le(n-1)!\,\mu(I).
\]
For $0\le l<n$, the coefficient of $e_{n-l}$ is $[t^l]P_{n-1}(1+t)
=[t^l](P_n(t)/t)=c(n,l+1)$, as required.
Indeed for $I=\mathfrak n^a$ we have $e_i=a^{n-i}$ in the
regular case and $P_n(a)/a=(n-1)!\binom{a+n-1}{n-1}$.
\end{proof}

\section{A discrete proof by counting ordinary powers}\label{sec:finite}

We give a second proof of Theorem~\ref{thm:lech}, including
the necessity of the conditions in Theorem~\ref{thm:eqall}.
We count monomials by columns as in Section~3, but use neither
convexity nor the volume formula nor Noether normalization.
All powers in this section are ordinary ideal powers.

\subsection{A finite power inequality}
Let $M$ be a proper monomial ideal of finite colength in
$k[X_1,\ldots,X_n]$. Write $M_B$ for the image obtained by
retaining just the variables in $B$, and let $L(N)$ be the
colength of a monomial ideal in its own polynomial ring.
For an axis $i$ put
\[
 L_{j,i}(q)=\binom{n-1}{j-1}^{-1}
       \sum_{\substack{|B|=j\\i\in B}} L(M_B^q),
 \qquad F_q(t)=1-(1-t)^{1/q}.
\]
For a series $U$ with zero constant term set
$A_{sj}(U)=[t^s]U(t)^j$ for $1\le j\le s$, and set the entries
above the diagonal to zero. Write $G_q(t)=1-(1-t)^q$.

\begin{proposition}\label{prop:finite}
For every integer $q\ge1$ and every axis $i$,
\begin{align}
 \sum_{j=1}^n A_{nj}(F_q)L_{j,i}(q)&\le L(M),\label{eq:finitepos}\\
 L(M^q)&\le\sum_{j=1}^n A_{nj}(G_q)L_{j,i}(1).
 \label{eq:finitesigned}
\end{align}
Both are equalities for all positive powers of the homogeneous maximal ideal.
\end{proposition}

\begin{proof}
We prove the signed estimate \eqref{eq:finitesigned} first.
Use $i$ as the height direction and fix an order on the other
$n-1$ coordinates. For $z\in\mathbb N^{n-1}$ let $H(z)$ be the least nonnegative
height giving a monomial of $M$ and $H_q(z)$ for the height of
$M^q$. Write $z_l=q u_l+r_l$ with $0\le r_l<q$. Start $q$ rows
at $u$ and give one extra unit of coordinate $l$ to $r_l$
consecutive rows in cyclic order. Use a single pointer throughout,
advancing once for each unit assigned. The rows $z^{(h)}$ sum
to $z$ and their degrees differ by at most one. Multiplication gives
\[
                H_q(z)\le\sum_{h=1}^q H(z^{(h)}).
\]
For $M=\mathfrak m^a$ the sum on the right is $(qa-|z|)_+$
by degree balance, so the bound is exact.

\smallskip
\noindent\emph{Counting the coefficient of a column.}
Sum over $z$ and average over the $(n-1)!$ coordinate orders.
Fix $w$ with support of size $s$. For fixed remainders and a
marked row $h$, let $D_l$ be the increment to that row in
coordinate $l$. There is exactly one choice $u=w-D$ if
$D_l=0$ off the support, and none otherwise. Only finitely many
$w$ have positive height.

Number rows $1,\ldots,q$ and start at row one. With $c_0=q-h$
and $c_l=(c_{l-1}+r_l)\bmod q$ (least nonnegative residue),
the marked row receives a unit precisely when $c_l<c_{l-1}$:
the offset $q-h$ in the running sum shifts visits to row $h$
to multiples of $q$. The marked row and remainders correspond
bijectively to words $c_0,\ldots,c_{n-1}$ on $q$ letters,
since consecutive differences recover the remainders modulo $q$.
A descent is allowed only at the $s$ positions of the support.

Cut between $c_{l-1}$ and $c_l$ at each allowed position $l$,
whether or not a descent occurs. This gives $s+1$ nonempty
weakly increasing blocks. A block of length $b$
has $\binom{q+b-1}{b}$ choices. Under the average over coordinate
orders the set of cuts is uniform over the $\binom{n-1}{s}$
possibilities. The block lengths thus run uniformly through
the compositions of $n$ into $s+1$ positive parts. Since
$\sum_{b\ge1}\binom{q+b-1}{b}t^b=(1-t)^{-q}-1$, the coefficient
of $H(w)$ in the bound is
\begin{equation}\label{eq:word}
 \frac{[t^n]\big((1-t)^{-q}-1\big)^{s+1}}{\binom{n-1}{s}}.
\end{equation}
In $L_{j,i}(1)$ the same column occurs with coefficient
$\binom{j-1}{s}/\binom{n-1}{s}$ by counting faces. The identity
\[
 \sum_{j\ge s+1}\binom{j-1}{s}G_q(t)^j
 =\left(\frac{G_q(t)}{1-G_q(t)}\right)^{s+1}
 =\big((1-t)^{-q}-1\big)^{s+1}
\]
therefore identifies \eqref{eq:word} with its coefficient on the
right of \eqref{eq:finitesigned}. In particular all collected
column coefficients are nonnegative.

\smallskip
\noindent\emph{Positive inversion.}
Apply \eqref{eq:finitesigned} on every $s$-face containing $i$
and average. Every $j$-face containing $i$ is sampled uniformly
by first drawing an $s$-face and then a $j$-face inside it.
Writing $\mathbf L(q)=(L_{s,i}(q))_{s=1}^n$ as a column, we get
$\mathbf L(q)\le A(G_q)\mathbf L(1)$ entrywise.
The coefficients of $F_q$ are nonnegative by the binomial
expansion, and
\[
 (A(F_q)A(G_q))_{sj}=[t^s]G_q(F_q(t))^j=[t^s]t^j .
\]
Multiplication by $A(F_q)$ preserves the inequalities and its
last row gives \eqref{eq:finitepos}. Equality for powers persists
on every face. For $q=1$ both matrices are the identity.
\end{proof}

For example, in dimension two, writing $B=\{i\}$,
\eqref{eq:finitesigned} reads
$L(M^q)\le q^2L(M)-\binom q2 L(M_B)$.
For $M=(X_1^2,X_2^2)$ one has $L(M^2)=12$ while the right
side at $q=2$ is $14$. Thus the estimate can be strict.

Put $c(n,j)=[x^j]P_n(x)$, and write $E_j$ for the mean of
$e(M_B)$ over all $j$-sets. Coefficientwise,
$qF_q(t)\to-\log(1-t)$, and
$[t^n](-\log(1-t))^j=j!c(n,j)/n!$ by expanding
$(1-t)^{-x}$. As $L(M_B^q)/q^j\to e(M_B)/j!$,
\eqref{eq:finitepos} gives the fixed-axis positive bound,
and averaging over $i$ gives
\begin{equation}\label{eq:discrete}
               \sum_{j=1}^n c(n,j)E_j\le n! L(M).
\end{equation}
For the signed estimate, divide \eqref{eq:finitesigned} by $q^n$
and use
\[
 q^{-n} A_{nj}(G_q)=[t^n]G_q(t/q)^j
 \longrightarrow [t^n](1-e^{-t})^j
 =(-1)^{n-j}j!S(n,j)/n!.
\]
This recovers Theorem~\ref{thm:ms} with the axis $i$ fixed.

\subsection{A multiplicity estimate from a colon ideal}
Suppose $n\ge2$. Set $e=e(M)$ and
$b_i=e(M_{[n]\setminus\{i\}})$. For $X^p\in M$ and $r\ge2$,
multiplication by $X^p$ embeds $R/(M^r:X^p)$ in $R/M^r$,
where $R=k[X_1,\ldots,X_n]$. Since $M^{r-1}\subseteq(M^r:X^p)$,
taking lengths gives
\[
 L(M^r)-L(M^{r-1})\le L(M^r+(X^p))
             \le\sum_i p_i L(M_{[n]\setminus\{i\}}^r).
\]
For the second bound each surviving monomial has some coordinate
less than $p_i$. Erasing that coordinate gives a standard monomial
on the corresponding face. For each projected monomial there are at most $p_i$ possible
values of the erased coordinate in the $i$th strip.
The first difference on the left has
leading term $e r^{n-1}/(n-1)!$ by the Hilbert--Samuel polynomial.
Hence $\sum b_i p_i\ge e$.

It follows that every monomial of weight $\sum b_i p_i<re$
survives modulo $M^r$. Take $h$ a common multiple of the $b_i$.
The box of exponents $0\le p_i<h/b_i$ has $h^n/\prod b_i$
elements. Its translates by $(u_i h/b_i)_i$ for $u_i\ge0$
integral and $\sum u_i\le\lfloor re/h\rfloor-n$ are disjoint
and all survive. Counting translates by stars and bars gives
\[
 L(M^r)\ge \frac{h^n}{\prod b_i}\binom{\lfloor re/h\rfloor}{n}
 \quad(r\gg0),\qquad \prod b_i\ge e^{n-1}.
\]
Apply this last bound to each $s$-variable restriction, $s\ge2$.
Multiplying over all such restrictions counts each $(s-1)$-set
$n-s+1$ times. Thus the geometric mean in size $s-1$ is at least
the geometric mean in size $s$ raised to $(s-1)/s$.
It follows that $E_j\ge e^{j/n}$. Together with
\eqref{eq:discrete} this gives the desired bound for $M$.

Suppose equality holds. If $a_i$ is the first pure power exponent on axis $i$,
then $e^{1/n}=E_1=\sum a_i/n$. Since $M$ contains the parameter ideal
of these powers, $e\le\prod a_i$ (count the boxes for the powers
of that parameter ideal). Thus all $a_i=a=e^{1/n}$.
Similarly $b_i\le a^{n-1}$, so the colon estimate forces
$|p|\ge a$ for every $X^p\in M$. Equality of colengths gives
$M=\mathfrak m^a$. The one-variable assertion follows directly.

\subsection{A filtration over the original residue field}
Choose generators $x_1,\ldots,x_m$ of $\mathfrak n$ in $A$.
Order exponents by increasing total degree, breaking ties
lexicographically. Put $F_u=(x^w:w\ge u)$ and let $F_{>u}$
be generated by the $x^w$ with $w>u$. For an ideal $K$ set
\[
 T_K=\{u:x^u\in K+F_{>u}\},\qquad
 \Delta_K=\mathbb N^m\setminus T_K ,
\]
where $\mathbb N$ includes zero. The successive quotients modulo
$K$ are cyclic and killed by $\mathfrak n$, and have length one
precisely on $\Delta_K$. Hence $\ell(A/K)=|\Delta_K|$ for an
ideal of finite colength. In particular $\ell(A/\mathfrak n^r)$
counts members of $\Delta_0$ of degree below $r$, because
$\mathfrak n^r\subseteq F_{>u}$ for $|u|<r$.
In general the filtration refines the $\mathfrak n$-adic one:
the degree-$d$ Hilbert function of $A/K$ counts the members of
$\Delta_K$ of degree $d$. Each $T_K$ is upward closed for
the coordinatewise order, by multiplication by monomials.
We also have $T_K+T_L\subseteq T_{KL}$. Indeed, for
$u\in T_K$ and $v\in T_L$,
write $x^u=f+h$, $x^v=g+h'$ with $f\in K$, $g\in L$ and
$h\in F_{>u}$, $h'\in F_{>v}$. Then
$x^{u+v}-fg=x^u h'+h x^v-hh'\in F_{>u+v}$.

Partition $\Delta_0$ into finitely many disjoint translates
$w+\mathbb N^B$ of coordinate orthants. Indeed choose an integer
$h\ge1$ larger than every coordinate of every minimal element
of $T_0$ in the coordinatewise order. There are only finitely many
by Dickson's lemma. Specify each coordinate either exactly
below $h$ or as at least $h$. Membership is constant on each
piece. Counting degrees below $r$ on a piece of dimension $s$
gives $r^s/s!+O(r^{s-1})$ for $s>0$ and eventually one for $s=0$.
Thus the largest dimension is $n$, with exactly $e(A)$ pieces
of that dimension.

For each nonempty free set $B$ define $N_B$ by the exponent
set $T_I\cap\mathbb N^B$. This is a proper monomial ideal of
finite colength, since $I$ is proper and contains a power of
$\mathfrak n$. In particular $L(N_B)=|\Delta_I\cap\mathbb N^B|
\le\ell(A/I)$. If $X^v\in N_B^r$, the product inclusion puts
$v$ in $T_{I^r}$ and upward closure puts $w+v$ there as well.
Thus translating back by $w$ embeds the surviving exponents in
each piece into the standard exponents of $N_B^r$. Summing over
pieces (including repeated free sets) gives
\[
 \ell(A/I^r)\le \#\{\text{zero-dimensional pieces}\}
       +\sum_{w+\mathbb N^B,\ |B|>0} L(N_B^r).
\]
Only the $n$-dimensional pieces contribute to the leading term.
Therefore
\[
 e(I)\le\sum_{\text{pieces of dimension }n}e(N_B)
              \le e(A)\max_{|B|=n\text{ among pieces}} e(N_B).
\]
Choose a maximizing piece and apply the monomial bound:
\[
 P_n\bigl((e(I)/e(A))^{1/n}\bigr)
 \le P_n(e(N_B)^{1/n})\le n! L(N_B)\le n!\ell(A/I).
\]
This proves \eqref{eq:lech}. If equality holds,
a maximizing piece must have $N_B=(X_i:i\in B)^a$ and
$L(N_B)=\ell(A/I)$. Thus $\Delta_I$ consists exactly of the
exponents on that face of degree below $a$. Reading the filtration
degree by degree gives $\mathfrak n^a\subseteq I$ by Nakayama,
$\operatorname{edim}(A/I)\le n$ and $e(I)=a^ne(A)$.
For a regular ring choose $m=n$ and a regular system of parameters.
Then $\ell(A/\mathfrak n^a)=\binom{a+n-1}{n}=\ell(A/I)$,
so $I=\mathfrak n^a$. The identity $e(I)=a^ne(A)$ gives the
remaining condition in Theorem~\ref{thm:eqall} by the associativity
formula and Rees's theorem.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.



\begin{thebibliography}{99}
\bibitem{BBE} A. Benito, A. Bravo and S. Encinas,
The asymptotic Samuel function and invariants of singularities,
\emph{Rev. Mat. Complut.} \textbf{37} (2024), 603--652.
\bibitem{BBE2} A. Benito, A. Bravo and S. Encinas,
The asymptotic Samuel functions and applications to resolution of singularities techniques,
\href{https://arxiv.org/abs/2506.14993v2}{arXiv:2506.14993v2} (2025).
\bibitem{BEG} A. Bravo, S. Encinas and J. Guill\'an-Rial,
On some properties of the asymptotic Samuel function,
\emph{Math. Nachr.} \textbf{298} (2025), 2401--2423.
\href{https://arxiv.org/abs/2307.11489v2}{arXiv:2307.11489v2}.
\bibitem{CL} H.-G. Chen and F. Liu, Asymptotic Lech bounds and Bertini flags,
\href{https://arxiv.org/abs/2610.17784}{arXiv:2610.17784} (2026).
\bibitem{GGV} K. Goel, R. V. Gurjar and J. K. Verma,
Minkowski inequality and equality for multiplicity of ideals of finite length in Noetherian local rings,
\href{https://arxiv.org/abs/1807.06309v2}{arXiv:1807.06309v2} (2019).
\bibitem{HMQS} C. Huneke, L. Ma, P. H. Quy and I. Smirnov,
Asymptotic Lech's inequality,
\emph{Adv. Math.} \textbf{372} (2020), 107296.
\href{https://arxiv.org/abs/1907.08344}{arXiv:1907.08344}.
\bibitem{HSV} C. Huneke, I. Smirnov and J. Validashti,
A generalization of an inequality of Lech relating multiplicity and colength,
\emph{Comm. Algebra} \textbf{47} (2019), 2436--2449.
\href{https://doi.org/10.1080/00927872.2018.1482307}{DOI}. \href{https://arxiv.org/abs/1711.06951v2}{arXiv:1711.06951v2}.
\bibitem{HS} C. Huneke and I. Swanson, \emph{Integral Closure of Ideals, Rings, and Modules},
London Math. Soc. Lecture Note Ser. 336, Cambridge University Press, 2006.
\bibitem{KT} A. Khovanskii and V. Timorin,
On the theory of coconvex bodies, \href{https://arxiv.org/abs/1308.1781}{arXiv:1308.1781}.
\bibitem{Lech} C. Lech, Note on multiplicities of ideals,
\emph{Ark. Mat.} \textbf{4} (1960), 63--86.
\bibitem{Lia} D.-M. Liakopoulos,
Reverse Brascamp--Lieb inequality and the dual Bollob\'as--Thomason inequality,
\href{https://arxiv.org/abs/1802.03364}{arXiv:1802.03364} (2018).
\bibitem{MS} L. Ma and I. Smirnov, Lech--Mumford constant and stability of local rings,
\href{https://arxiv.org/abs/2508.19893v2}{arXiv:2508.19893v2} (2025).
\bibitem{Rees} D. Rees, $a$-transforms of local rings and a theorem on multiplicities of ideals,
\emph{Proc. Cambridge Philos. Soc.} \textbf{57} (1961), 8--17.
\bibitem{RS} D. Rees and R. Y. Sharp, On a theorem of B. Teissier on multiplicities of ideals in local rings,
\emph{J. London Math. Soc.} (2) \textbf{18} (1978), 449--463.
\bibitem{Sch} R. Schneider, A Brunn--Minkowski theory for coconvex sets of finite volume,
\href{https://arxiv.org/abs/1706.03573}{arXiv:1706.03573}.
\end{thebibliography}
\end{document}